\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\N}{\mathbb{N}}

\title{Exact Complementarity and Sharp Discrepancy Bounds\\
for Rational Beatty-Type Sequences}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems independently verified in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $p, q \in \N$ be coprime integers satisfying $1 \le p < q$, and consider the complementary rational slopes $\alpha = q / p$ and $\beta = q / (q - p)$, which satisfy $1/\alpha + 1/\beta = 1$. We study the rational Beatty-type sequences $B_1(k) = \lfloor kq / p \rfloor$ and $B_2(k) = \lfloor kq / (q - p) \rfloor$ over the natural numbers and give a complete, self-contained, and Lean~4.37.1 machine-verified account of their exact finite structure. We prove: (i) strict monotonicity and injectivity of both $B_1$ and $B_2$; (ii) exact disjointness on the fundamental periods $\{1, \dots, p - 1\}$ and $\{1, \dots, q - p - 1\}$; (iii) the exact closed-form counting functions $c_1(N) = \lfloor ((N + 1)p - 1)/q \rfloor$ and $c_2(N) = \lfloor ((N + 1)(q - p) - 1)/q \rfloor$, yielding the finite Rayleigh--Beatty complementarity identity $c_1(N) + c_2(N) = N$ for all $0 \le N \le q - 2$, the exact gap at $q - 1$ where $c_1(q - 1) + c_2(q - 1) = q - 2$, and the exact partition of $\{1, \dots, q - 2\}$; (iv) the exact period collision $B_1(p) = B_2(q - p) = q$ together with quasi-periodicity of both sequences and their counting functions; (v) sharp one-sided discrepancy bounds $\lfloor Np / q \rfloor \le c_1(N) \le \lfloor Np / q \rfloor + 1$ (and hence $|c_1(N) - \lfloor Np / q \rfloor| \le 1$), with exact characterization $c_1(N) = \lfloor Np / q \rfloor \iff (Np \bmod q) \le q - p$, equality whenever $q \mid N$, and sharpness attained at $N = B_1(1)$ for all coprime $2 \le p < q$; and (vi) the exact Hermite--Beatty sum identities $2\sum_{i=1}^{p-1} B_1(i) = (p - 1)(q - 1)$ and $2\sum_{j=1}^{q-p-1} B_2(j) = (q - p - 1)(q - 1)$. Every definition and theorem is formalized from first principles in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

The classical Rayleigh--Beatty theorem \cite{Rayleigh1894,Beatty1926} asserts that if $\alpha, \beta > 1$ are \emph{irrational} real numbers satisfying
\[
  \frac{1}{\alpha} + \frac{1}{\beta} = 1,
\]
then the two Beatty sequences $\{\lfloor n\alpha \rfloor : n \ge 1\}$ and $\{\lfloor n\beta \rfloor : n \ge 1\}$ partition the positive integers $\N_{\ge 1}$: every positive integer appears in exactly one of the two sequences. (See \cite{GKP1994} for an elementary exposition and connections to floor-function identities and lattice-point counting.)

When $\alpha$ and $\beta$ are \emph{rational}, exact partitioning of all of $\N_{\ge 1}$ breaks down at multiples of the common denominator because both sequences collide at the period boundary. Nevertheless, on a single fundamental period the rational analogue retains an exact and remarkably clean combinatorial structure, including a sharp omission right before the collision point.

Let $p, q \in \N$ satisfy
\begin{equation}\label{eq:params}
  1 \le p < q, \qquad \gcd(p, q) = 1.
\end{equation}
Setting $\alpha = q / p$ and $\beta = q / (q - p)$, we have $\alpha, \beta > 1$ and $1/\alpha + 1/\beta = p/q + (q - p)/q = 1$.

\begin{definition}[Rational Beatty-type sequences and counting functions]
For $p, q, k, N \in \N$, define
\[
  B_1(p, q, k) = \left\lfloor \frac{kq}{p} \right\rfloor, \qquad
  B_2(p, q, k) = \left\lfloor \frac{kq}{q - p} \right\rfloor,
\]
and the associated counting functions
\[
  c_1(p, q, N) = \bigl|\{i \ge 1 : B_1(p, q, i) \le N\}\bigr|, \qquad
  c_2(p, q, N) = \bigl|\{j \ge 1 : B_2(p, q, j) \le N\}\bigr|.
\]
When $p, q$ are fixed we suppress them and write $B_1(k), B_2(k), c_1(N), c_2(N)$. We also define the fundamental-period sums
\[
  S_1(p, q) = \sum_{i=1}^{p-1} B_1(p, q, i), \qquad
  S_2(p, q) = \sum_{j=1}^{q-p-1} B_2(p, q, j).
\]
\end{definition}

A key structural feature used throughout both our proofs and our Lean~4 formalization is the exact \emph{parameter symmetry}
\[
  B_2(p, q, k) = B_1(q - p, q, k), \qquad
  c_2(p, q, N) = c_1(q - p, q, N), \qquad
  S_2(p, q) = S_1(q - p, q).
\]
Since $\gcd(p, q) = 1$ implies $\gcd(q - p, q) = 1$, every theorem established for $(B_1, c_1, S_1)$ across all coprime pairs $1 \le p < q$ transfers immediately to $(B_2, c_2, S_2)$.

\section{Monotonicity, Injectivity, and Periodicity}

\begin{theorem}[Strict monotonicity and injectivity]\label{thm:mono}
Let $1 \le p < q$. For all $k \in \N$,
\[
  B_1(k) + 1 \le B_1(k + 1) \qquad\text{and}\qquad B_2(k) + 1 \le B_2(k + 1).
\]
Consequently, both $B_1$ and $B_2$ are strictly increasing and injective on $\N$, and satisfy $B_1(k) \ge k$ and $B_2(k) \ge k$ for all $k \in \N$.
\end{theorem}

\begin{proof}
Since $p < q$, we have $kq + p \le kq + q = (k + 1)q$. Taking integer division by $p > 0$ yields
\[
  B_1(k) + 1 = \left\lfloor \frac{kq}{p} \right\rfloor + 1 = \left\lfloor \frac{kq + p}{p} \right\rfloor \le \left\lfloor \frac{(k + 1)q}{p} \right\rfloor = B_1(k + 1).
\]
Strict monotonicity and injectivity follow by induction and trichotomy; since $B_1(0) = 0$, induction also gives $k \le B_1(k)$. The assertions for $B_2$ follow by replacing $p$ with $q - p$.
\end{proof}

\begin{theorem}[Period collision and quasi-periodicity]\label{thm:period}
Let $1 \le p < q$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $B_1(p) = q$, $B_2(q - p) = q$, and hence $B_1(p) = B_2(q - p)$.
  \item For all $k \in \N$, $B_1(k + p) = B_1(k) + q$ and $B_2(k + (q - p)) = B_2(k) + q$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct computation gives $B_1(p) = (pq)/p = q$ and $B_1(k + p) = (kq + pq)/p = B_1(k) + q$. Replacing $p$ with $q - p$ gives the corresponding statements for $B_2$.
\end{proof}

\section{Fundamental Period Disjointness and the Gap at $q - 1$}

\begin{lemma}[Strict floor bounds]\label{lem:strict}
Let $1 \le p < q$ with $\gcd(p, q) = 1$. For every $1 \le i < p$, we have $p \nmid iq$ and hence
\[
  B_1(i)\,p < iq < (B_1(i) + 1)\,p.
\]
\end{lemma}

\begin{proof}
If $p \mid iq$, then $\gcd(p, q) = 1$ implies $p \mid i$, contradicting $1 \le i < p$. Thus $(iq \bmod p) \in \{1, \dots, p - 1\}$, and Euclidean division gives the two strict inequalities.
\end{proof}

\begin{theorem}[Exact range bounds and omission of $q - 1$]\label{thm:gap}
Let $1 \le p < q$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For all $1 \le i < p$, $1 \le B_1(i) \le q - 2$; and for all $1 \le j < q - p$, $1 \le B_2(j) \le q - 2$.
  \item For all $i, j \in \N$, $B_1(i) \ne q - 1$ and $B_2(j) \ne q - 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), Theorem~\ref{thm:mono} gives $B_1(i) \ge i \ge 1$ and $B_1(i) \le B_1(p - 1)$. Moreover,
\[
  (p - 1)q = pq - q < pq - p = (q - 1)p
\]
since $p < q$, so $B_1(p - 1) = \lfloor (p - 1)q/p \rfloor < q - 1$, i.e., $B_1(p - 1) \le q - 2$. For (ii), if $i < p$ then $B_1(i) \le q - 2$, while if $i \ge p$ then $B_1(i) \ge B_1(p) = q$. The statements for $B_2$ follow by symmetry.
\end{proof}

\begin{theorem}[Exact disjointness on the fundamental period]\label{thm:disjoint}
Let $1 \le p < q$ with $\gcd(p, q) = 1$. For all $1 \le i < p$ and $1 \le j < q - p$,
\[
  B_1(i) \ne B_2(j).
\]
\end{theorem}

\begin{proof}
Suppose for contradiction that $m = B_1(i) = B_2(j)$. By Lemma~\ref{lem:strict} applied to both $p$ and $q - p$ (using $\gcd(q - p, q) = 1$), we obtain
\[
  mp < iq < (m + 1)p \qquad\text{and}\qquad m(q - p) < jq < (m + 1)(q - p).
\]
Adding these two strict inequalities gives $mq < (i + j)q < (m + 1)q$, so $m < i + j < m + 1$, a contradiction since $m, i, j \in \N$.
\end{proof}

\section{Exact Counting Functions and Finite Rayleigh--Beatty Partition}

\begin{theorem}[Closed-form counting functions and periodicity]\label{thm:count}
Let $1 \le p < q$. For every $N \in \N$,
\[
  c_1(N) = \left\lfloor \frac{(N + 1)p - 1}{q} \right\rfloor, \qquad
  c_2(N) = \left\lfloor \frac{(N + 1)(q - p) - 1}{q} \right\rfloor.
\]
Moreover, $c_1(N + q) = c_1(N) + p$ and $c_2(N + q) = c_2(N) + (q - p)$ for all $N \in \N$.
\end{theorem}

\begin{proof}
Since $B_1(i) \ge i$, any $i \ge 1$ with $B_1(i) \le N$ satisfies $1 \le i \le N$. For any $i \in \N$, Euclidean division gives
\begin{align*}
  B_1(i) \le N
  &\iff \left\lfloor \frac{iq}{p} \right\rfloor \le N
   \iff iq < (N + 1)p \\
  &\iff iq \le (N + 1)p - 1
   \iff i \le \left\lfloor \frac{(N + 1)p - 1}{q} \right\rfloor.
\end{align*}
Since $p < q$, this upper bound is at most $N$, so the count of matching $i \in \{1, \dots, N\}$ equals $\lfloor ((N + 1)p - 1)/q \rfloor$. Periodicity follows immediately from $((N + q + 1)p - 1) = ((N + 1)p - 1) + pq$.
\end{proof}

\begin{theorem}[Exact complementarity and boundary drop]\label{thm:comp}
Let $1 \le p < q$ with $\gcd(p, q) = 1$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For every $0 \le N \le q - 2$,
  \[
    c_1(N) + c_2(N) = N.
  \]
  \item At $N = q - 1$,
  \[
    c_1(q - 1) + c_2(q - 1) = q - 2.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), since $\gcd(p, q) = 1$ and $1 \le N + 1 \le q - 1$, we have $q \nmid (N + 1)p$ and $q \nmid (N + 1)(q - p)$. Thus both remainders $r_1 = (N + 1)p \bmod q$ and $r_2 = (N + 1)(q - p) \bmod q$ lie in $\{1, \dots, q - 1\}$. Consequently, subtracting $1$ does not change either quotient:
\[
  c_1(N) = \left\lfloor \frac{(N + 1)p}{q} \right\rfloor, \qquad
  c_2(N) = \left\lfloor \frac{(N + 1)(q - p)}{q} \right\rfloor.
\]
Adding the two Euclidean divisions gives $q(c_1(N) + c_2(N)) + (r_1 + r_2) = q(N + 1)$. Since $q \mid (r_1 + r_2)$ and $0 < r_1 + r_2 < 2q$, we must have $r_1 + r_2 = q$, and therefore $c_1(N) + c_2(N) = N$.

For (ii), Theorem~\ref{thm:count} gives $c_1(q - 1) = \lfloor (qp - 1)/q \rfloor = p - 1$ and $c_2(q - 1) = \lfloor (q(q - p) - 1)/q \rfloor = q - p - 1$, whose sum is $q - 2$.
\end{proof}

\begin{theorem}[Finite Rayleigh--Beatty partition theorem]\label{thm:partition}
Let $1 \le p < q$ with $\gcd(p, q) = 1$. For every $m \in \{1, 2, \dots, q - 2\}$, exactly one of the following holds:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item there exists $i \in \{1, \dots, p - 1\}$ with $B_1(i) = m$; or
  \item there exists $j \in \{1, \dots, q - p - 1\}$ with $B_2(j) = m$.
\end{enumerate}
\end{theorem}

\begin{proof}
Uniqueness of the branch follows directly from Theorem~\ref{thm:disjoint}. For existence, Theorem~\ref{thm:comp}(i) applied at $m$ and $m - 1$ yields
\[
  \bigl(c_1(m) - c_1(m - 1)\bigr) + \bigl(c_2(m) - c_2(m - 1)\bigr) = 1.
\]
Since both counting functions are nondecreasing, at least one increment equals $1$. By Theorem~\ref{thm:count}, $c_1(m) = c_1(m - 1) + 1$ holds if and only if $B_1(i) = m$ for some $i \ge 1$; because $m \le q - 2 < q = B_1(p)$, monotonicity forces $i < p$. The case $c_2(m) = c_2(m - 1) + 1$ is identical.
\end{proof}

\section{Sharp Discrepancy Bounds}

\begin{theorem}[Sharp discrepancy bounds and equality characterization]\label{thm:disc}
Let $1 \le p < q$. For every $N \in \N$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $\displaystyle \left\lfloor \frac{Np}{q} \right\rfloor \le c_1(N) \le \left\lfloor \frac{Np}{q} \right\rfloor + 1$, and in particular $\displaystyle \left| c_1(N) - \left\lfloor \frac{Np}{q} \right\rfloor \right| \le 1$.
  \item $\displaystyle c_1(N) = \left\lfloor \frac{Np}{q} \right\rfloor \iff (Np \bmod q) \le q - p$. In particular, $c_1(N) = \lfloor Np / q \rfloor$ whenever $q \mid N$.
  \item \emph{(Sharpness)} If $2 \le p < q$ and $\gcd(p, q) = 1$, then at $N = B_1(1) = \lfloor q / p \rfloor$ we have
  \[
    c_1(N) = \left\lfloor \frac{Np}{q} \right\rfloor + 1 = 1.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:count},
\[
  c_1(N) = \left\lfloor \frac{Np + (p - 1)}{q} \right\rfloor
         = \left\lfloor \frac{Np}{q} \right\rfloor + \left\lfloor \frac{(Np \bmod q) + (p - 1)}{q} \right\rfloor.
\]
Since $0 \le (Np \bmod q) + (p - 1) \le (q - 1) + (p - 1) < 2q$, the second term lies in $\{0, 1\}$, establishing (i). It equals $0$ if and only if $(Np \bmod q) + (p - 1) < q$, i.e., $(Np \bmod q) \le q - p$, proving (ii).

For (iii), Lemma~\ref{lem:strict} at $i = 1$ gives $B_1(1)\,p < q < (B_1(1) + 1)\,p$. Hence $\lfloor B_1(1)\,p / q \rfloor = 0$, while $q \le (B_1(1) + 1)p - 1 < q + p < 2q$ gives $c_1(B_1(1)) = 1$.
\end{proof}

\section{Exact Hermite--Beatty Sum Identities}

\begin{theorem}[Hermite--Beatty sums]\label{thm:sums}
Let $1 \le p < q$ with $\gcd(p, q) = 1$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For every $1 \le i < p$, $B_1(i) + B_1(p - i) = q - 1$.
  \item $\displaystyle 2 S_1(p, q) = (p - 1)(q - 1)$ and $\displaystyle 2 S_2(p, q) = (q - p - 1)(q - 1)$.
  \item $\displaystyle 2\bigl(S_1(p, q) + S_2(p, q)\bigr) = (q - 2)(q - 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), Lemma~\ref{lem:strict} applied to $i$ and $p - i$ gives
\[
  B_1(i)\,p < iq < (B_1(i) + 1)\,p \qquad\text{and}\qquad
  B_1(p - i)\,p < (p - i)q < (B_1(p - i) + 1)\,p.
\]
Adding yields $(B_1(i) + B_1(p - i))p < pq < (B_1(i) + B_1(p - i) + 2)p$, so $B_1(i) + B_1(p - i) = q - 1$. For (ii), reversing the summation index and applying (i) gives
\[
  2 S_1(p, q) = \sum_{i=1}^{p-1} \bigl(B_1(i) + B_1(p - i)\bigr) = \sum_{i=1}^{p-1} (q - 1) = (p - 1)(q - 1).
\]
The formula for $S_2$ follows by replacing $p$ with $q - p$. Adding the two identities gives (iii), which agrees with $2\sum_{m=1}^{q-2} m = (q - 2)(q - 1)$ from Theorem~\ref{thm:partition}.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} records concrete evaluations of our invariants and sharp discrepancy witnesses, each cross-checked by \texttt{\#eval} inside the Lean~4 formalization \texttt{Paper04.lean}.

\begin{table}[ht]
\centering
\caption{Exact Hermite--Beatty sums and sharp discrepancy witnesses verified by Lean~4 \texttt{\#eval}.}
\label{tab:examples}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$p$ & $q$ & $q - p$ & $S_1(p, q)$ & $S_2(p, q)$ & $2(S_1 + S_2)$ & $(q-2)(q-1)$ & $N = B_1(1)$ & $c_1(N) - \lfloor Np/q \rfloor$ \\
\midrule
$2$ & $5$  & $3$ & $2$  & $4$  & $12$  & $12$  & $2$ & $1 - 0 = 1$ \\
$3$ & $7$  & $4$ & $6$  & $9$  & $30$  & $30$  & $2$ & $1 - 0 = 1$ \\
$3$ & $8$  & $5$ & $7$  & $14$ & $42$  & $42$  & $2$ & $1 - 0 = 1$ \\
$4$ & $9$  & $5$ & $12$ & $16$ & $56$  & $56$  & $2$ & $1 - 0 = 1$ \\
$5$ & $12$ & $7$ & $22$ & $33$ & $110$ & $110$ & $2$ & $1 - 0 = 1$ \\
$5$ & $13$ & $8$ & $24$ & $42$ & $132$ & $132$ & $2$ & $1 - 0 = 1$ \\
\bottomrule
\end{tabular}
\end{table}

For $(p, q) = (2, 5)$, the fundamental-period sequences are $B_1(1) = 2$ and $B_2(1) = 1, B_2(2) = 3$, which partition $\{1, 2, 3\}$. The value $q - 1 = 4$ is omitted by both sequences, and the first collision occurs at $B_1(2) = B_2(3) = 5 = q$.

\section{Formal Verification}

All definitions and theorems in this paper have been formalized from first principles in a completely self-contained Lean~4.37.1 file (\texttt{Paper04.lean}, namespace \texttt{HexagonPapers.Paper04}) with no Mathlib and no external imports. The standalone package in \texttt{anc/} builds directly via \texttt{lake build}. Every audited theorem was checked via \texttt{\#print axioms} and depends solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero \texttt{admit}, and zero custom axioms.

\begin{table}[ht]
\centering
\caption{Summary of machine-verified Lean~4.37.1 theorems in \texttt{Paper04.lean}.}
\label{tab:lean}
\small
\begin{tabular}{@{}lp{0.58\textwidth}l@{}}
\toprule
Result in paper & Lean~4 theorem name & Status \\
\midrule
Theorem~\ref{thm:mono} & \texttt{B1\_strictMono}, \texttt{B1\_injective}, \texttt{B2\_strictMono}, \texttt{B2\_injective} & Verified \\
Theorem~\ref{thm:period} & \texttt{B1\_period\_collision}, \texttt{B1\_periodic}, \texttt{B2\_periodic} & Verified \\
Theorem~\ref{thm:gap} & \texttt{B1\_mem\_interval}, \texttt{B2\_mem\_interval}, \texttt{B1\_ne\_q\_sub\_one}, \texttt{B2\_ne\_q\_sub\_one} & Verified \\
Theorem~\ref{thm:disjoint} & \texttt{B1\_B2\_disjoint\_period} & Verified \\
Theorem~\ref{thm:count} & \texttt{countB1\_eq}, \texttt{countB2\_eq}, \texttt{countB1\_periodic}, \texttt{countB2\_periodic} & Verified \\
Theorem~\ref{thm:comp} & \texttt{countB1\_add\_countB2\_eq}, \texttt{countB1\_add\_countB2\_at\_q\_sub\_one} & Verified \\
Theorem~\ref{thm:partition} & \texttt{rayleigh\_beatty\_partition} & Verified \\
Theorem~\ref{thm:disc}(i) & \texttt{countB1\_discrepancy\_bounds}, \texttt{countB1\_abs\_discrepancy\_le\_one} & Verified \\
Theorem~\ref{thm:disc}(ii) & \texttt{countB1\_eq\_floor\_iff}, \texttt{countB1\_eq\_floor\_of\_dvd} & Verified \\
Theorem~\ref{thm:disc}(iii) & \texttt{countB1\_discrepancy\_sharp} & Verified \\
Theorem~\ref{thm:sums} & \texttt{B1\_pair\_sum}, \texttt{two\_mul\_sumB1}, \texttt{two\_mul\_sumB2}, \texttt{two\_mul\_total\_sum} & Verified \\
\bottomrule
\end{tabular}
\end{table}


\begin{thebibliography}{9}

\bibitem{Rayleigh1894}
J.~W.~Strutt (Lord Rayleigh),
\emph{The Theory of Sound}, Vol.~I, 2nd~ed.,
Macmillan, London, 1894, \S{}92a.

\bibitem{Beatty1926}
S.~Beatty,
Problem~3173,
\emph{Amer.\ Math.\ Monthly} \textbf{33} (1926), no.~3, 159.
Solution by S.~Beatty, A.~Ostrowski, J.~Hyslop, and A.~C.~Aitken,
\emph{Amer.\ Math.\ Monthly} \textbf{34} (1927), no.~3, 159--160.

\bibitem{GKP1994}
R.~L.~Graham, D.~E.~Knuth, and O.~Patashnik,
\emph{Concrete Mathematics: A Foundation for Computer Science}, 2nd~ed.,
Addison-Wesley, Reading, MA, 1994, Chapter~3.

\end{thebibliography}
\end{document}